\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{154F65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={The price of one random step in online PCA},pdfauthor={Kunal Tyagi}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Reg}{\mathcal R}
\newcommand{\val}{\mathcal V}
\newcommand{\ort}{\operatorname{orth}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\allowdisplaybreaks[1]
\title{\bfseries The price of one random step in online PCA}
\author{Kunal Tyagi\\[2pt]\small\href{mailto:hello.jay.tyagi@gmail.com}{\texttt{hello.jay.tyagi@gmail.com}}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Can a better distribution of the learning rate remove the extra logarithm in randomized Oja iteration? For a single nonnegative real step kept throughout the run, we give a negative answer. The step and initial frame may have any joint law. Against oblivious positive semidefinite gains bounded by the identity, the minimax expected signed regret at rank $k$ has order
\[
 m\min\{T,\sqrt{Td\log(e+T/d)}\},\qquad
 m=\min(k,n-k),\quad d=\log(n/m).
\]
One distribution of streams of rank-$k$ projectors works against every draw. It mixes constant directions, complementary pairs and a continuum of tilted cycles. The mixing measure pays for the negative regret that can otherwise invalidate a lower bound in expectation. We obtain matching rates under trace and step caps. In specified regimes we also bound static regret when the advantage of choosing a fresh best frame each round is at most $B$. For fixed dimension, the entire random initialization, including the step, requires and admits order $\log T$ bits for this rate in exact arithmetic. The results concern one update rule. They give no general obstruction to linear-memory online PCA.
\end{abstract}

\section{The question}

A learner chooses an orthonormal frame $W_t\in\R^{n\times k}$ before seeing the gain $A_t$. It earns $\tr(W_t^\top A_tW_t)$, observes $A_tW_t$ and updates by
\begin{equation}\label{oja}
 W_{t+1}=\ort((I+\mu A_t)W_t).
\end{equation}
Here $\ort$ returns any orthonormal basis of the column space. Draw a finite $\mu\ge0$ jointly with $W_1$ before play. There is no independence or moment assumption on this pair. All gains are real symmetric with $0\preceq A_t\preceq I$, and their sequence is fixed before the draw. Write $\Lambda_k$ for the sum of the $k$ largest eigenvalues. We measure
\[
 \Reg=\Lambda_k\Big(\sum_{t=1}^T A_t\Big)
       -\sum_{t=1}^T \tr(W_t^\top A_tW_t).
\]
Our objective is the expectation of this signed quantity. The learner can outperform the best fixed frame. Discarding those outcomes changes the problem.

Buzaglo, Garber, Hazan and Shamir (BGHS)~\cite[Theorems~1 and 3]{bghs} showed that a horizon-dependent base $\eta$ and a step $\mu=\eta/U$ with one uniform $U$ on $(0,1)$ independent of a Haar initial frame yield sublinear expected regret at fixed dimension. Their discussion asks about removing logarithms. Zheng~\cite[Theorem~1]{zheng} showed linear worst-case regret in the plane for each prescribed deterministic step with uniform initialization. Corollary~8 there permits any known initialization law, and Lemma~9 lifts the vector obstruction to higher dimensions. The hard sequence may depend on the prescribed step. Neither conclusion determines the value when the adversary knows the distribution of the step but cannot see its realization. In particular, an input chosen after the draw would exchange a supremum and an expectation.

Take $1\le k<n$, $T\ge1$ and set $m=\min(k,n-k)$, $d=\log(n/m)$ and $H=md$. All unlabeled logarithms are natural. At $k=n$ there is only one action as a projector. Throughout, comparison constants are absolute.

\begin{theorem}[Spectral gains]\label{main}
The infimum over all joint laws in \eqref{oja} of the worst expected regret satisfies
\begin{equation}\label{mainrate}
 \inf_{\mathcal L(\mu,W_1)}\sup_{(A_t)}\E\Reg \asymp m\min\{T,\sqrt{Td\log(e+T/d)}\}.
\end{equation}
A single distribution on streams of rank-$k$ orthogonal projectors gives the lower bound simultaneously for every deterministic pair $(\mu,W_1)$. A law supported on $[0,1]$ attains the upper bound on all positive contractions.
\end{theorem}

In the plane this is $\Theta(\sqrt{T\log T})$ against unit rank-one projectors. The unrestricted full-information order is $\Theta(\sqrt T)$ there, and more generally $m\min\{T,\sqrt{Td}\}$ up to constants~\cite{nie}. Thus the extra factor is intrinsic to \eqref{oja} even if the step law is designed with complete knowledge of the horizon. The claim does not cover steps which change with time, other real states, complex steps, restarting or aggregation.

\paragraph{Why the prescribed law alone is easier.}
On even horizons at rank one in the plane, alternating complementary projections charge order $T\E\min(1,\mu)$ after randomizing their common basis. This is also a consequence of the reset in Zheng's Proposition~7. For the BGHS family with $\eta\le1$ the expectation is $\eta\log(e/\eta)$. Their prescribed planar base already gives the sharp order by this calculation and their Theorem~1. A different law can make this expectation arbitrarily small. The work in Theorem~\ref{main} is to exclude every such choice.

\paragraph{A pair of averages.}
BGHS average analytic growth over the learner's steps, and use the size of a set of good scales in their confidence argument~\cite[Lemma~11]{bghs}. We average over the adversary's upper cutoffs $z$. For steps in $[s,z]$ a tilted cycle charges order $sT/z$ up to an initialization term. A large step may profit by order $T$ outside that interval. Integrating with respect to $\dd z$ gives a logarithm on the covered scales while the length of the profitable range is at most the step itself. Complementary pairs pay precisely this last cost. A separate constant stream pays for small steps. This also explains the importance of signed regret.

\section{Trace caps and an instance-dependent comparison}\label{rates}

Allow a per-round trace cap $1\le b\le n$. A second way to restrict the adversary is to bound
\begin{equation}\label{defD}
 D=\sum_t\Lambda_k(A_t)-\Lambda_k\Big(\sum_t A_t\Big).
\end{equation}
This is exactly what the best fixed frame loses to a fresh best frame each round. It can vanish on a stream with large total gain. Write
\[
 \rho=\min(k,b)(1-k/n),\qquad S=\rho T .
\]
Then $0\le D\le S$, by comparing the fixed optimum with a uniform frame and using $\tr A_t\ge\Lambda_k(A_t)$. The value $\val(M,B)$ is the infimum of worst expected regret over joint laws with $0\le\mu\le M$ when $D\le B$. The public parameters include $n,k,T,b,M,B$. The symbol $M=\infty$ allows arbitrarily large finite steps.

\begin{theorem}[Trace, step and comparator budgets]\label{caps}
The following bounds hold uniformly.
\begin{enumerate}
\item For $1\le M\le\infty$ with no extra comparator restriction,
\begin{equation}\label{wide}
 \val(M,S)\asymp\min\{S,\sqrt{SH\log(e+S/H)}\}.
\end{equation}
\item For $0<M\le1$ and every $0\le B\le S$,
\begin{equation}\label{narrow}
 \val(M,B)\asymp
 \min\left\{S,\ \frac H M+
 \sqrt{BH\left(\log(e+B/H)+1/M\right)}\right\}.
\end{equation}
For $b\ge n/2$ this holds also for $1<M\le\infty$ with $M$ on the right replaced by one.
\item At $M=0$ the exact value is $S$ for every $B$.
\end{enumerate}
\end{theorem}

\paragraph{Some consequences.}
At $b=n$ we have $m/2\le\rho\le m$. At $b=1$ and $k\le n/2$, \eqref{wide} becomes
$\min\{T,\sqrt{Tk\log(n/k)\log(e+T/(k\log(n/k)))}\}$ up to constants. In this trace regime the unrestricted full-information order is $\min\{T,\sqrt{kT}\}$~\cite{nie}. When $k>n/2$ and $b=1$, \eqref{wide} instead gives
\[
 m\min\left\{T/n,\sqrt{(T/n)d\log(e+T/(nd))}\right\}
\]
up to constants. In the plane, restricting $\mu\le T^{-1/2}$ raises the unrestricted-input order to $T^{3/4}$. Merely clipping at a fixed positive constant retains the order in Theorem~\ref{main}.

The condition on the comparator is an inequality $D\le B$. Our lower bound uses streams with smaller gaps, sometimes zero. For $b<n/2$ and $M>1$ we leave the general partial-budget problem open. This qualification does not affect \eqref{wide}.

\section{An upper bound by reweighting the real step}\label{upper}
We first give an analytic comparison in the precise form we use. The reciprocal-uniform case follows from the averaging argument of BGHS, Lemmas~8--9. The elementary proof below also identifies the obstruction to an atomic law in this particular analytic comparison.

\begin{lemma}[Boundary average]\label{average}
Let $f$ be rational, holomorphic at every finite point of the closed right half-plane, with $|f|\le1$ there and $f(0)=1$. For $X=\eta/U$ with $\eta>0$ and $U$ uniform on $(0,1)$,
\[
 \E\frac{-\log|f(X)|}{X}\le-\operatorname{Re} f'(0).
\]
More generally a law on $(0,\infty)$ satisfies this for every such $f$ if and only if it satisfies it for $f(z)=(r-z)/(r+z)$ at every $r>0$.
\end{lemma}
\begin{proof}
Remove the finitely many open half-plane zeros $a$, with multiplicity, by dividing by $(z-a)/(z+\bar a)$. Each division preserves the bound one by the disk Schwarz lemma in the variable given by this factor. For the zero-free remainder $g$, the function $u=-\log|g|$ is nonnegative harmonic with $u(0)=0$. The disk Harnack inequality after mapping $s>0$ to zero by $(z-s)/(z+s)$ gives $u(x)\le(x/s)u(s)$ for $x>s$. Thus $u(x)/x\le u'(0)$ pointwise.

For one zero put $r=|a|$, $c=\operatorname{Re} a/r$ and $t=x/r$. With $\ell(t)=\log|(1+t)/(1-t)|$, convexity gives
\[
 -\log\left|\frac{x-a}{x+\bar a}\right|
 =\operatorname{arctanh}\frac{2ct}{1+t^2}\le c\,\ell(t).
\]
The derivative of the left side at zero is $2c/r$. This proves sufficiency of the stated tests by adding derivatives of negative log moduli. Necessity follows by substitution.

For the reciprocal-uniform law set $q=\eta/r$. The required scalar estimate is
\[
 q\int_q^\infty\frac{\ell(t)}{t^3}\dd t
  =1+\frac{1-q^2}{2q}\ell(q)\le2 .
\]
An antiderivative of the integrand is $-1/t+(1-t^{-2})\ell(t)/2$, continuous by a limit at one. For $q<1$ use $\ell(q)\le 2q/(1-q^2)$, and at $q=1$ use the limit. This proves the lemma.
\end{proof}
A positive atom at $r$ fails its own test. Discrete steps can still work for the original finite-horizon problem, as Section~\ref{bits} will show.

\subsection{A loss relative to the best current frame}

The product normalization by the leading singular volumes, the expression $D$ as the deficit at zero and the Gaussian volume comparison already occur in BGHS~\cite[Sec.~5.2]{bghs}. We need a step-dependent bound on the loss to a fresh optimal frame, and a dimension factor that also accounts for the omitted subspace.

For a fixed $x>0$ define
\[
 F(z)=(I+zA_T)\cdots(I+zA_1),\qquad
 q_t(z)=\prod_{j=1}^k(1+z\lambda_j(A_t)),\quad q=\prod_t q_t .
\]
Eigenvalues are in decreasing order. Take a fixed optimal frame $V$ for the sum and put
$f(z)=\det(V^\top F(z)V)/q(z)$. In the right half-plane the numbers $|1+z\lambda|$ increase with $\lambda\ge0$. The product of the first $k$ singular values is the operator norm of the $k$th exterior power. Submultiplicativity and compression therefore give $|f(z)|\le1$. The denominator has no zero there. Differentiating at zero gives $f(0)=1$ and $f'(0)=-D$.

Let $\vol(Y)=\det(Y^\top Y)^{1/2}$ for real matrices of full column rank. Write $\Delta_t(W)=\Lambda_k(A_t)-\tr(W^\top A_tW)$ and $w(x)=(1+x)^{-2}$.
\begin{lemma}\label{local}
For any orthonormal $W$,
\[
 \log q_t(x)-\log\vol((I+xA_t)W)\ge xw(x)\Delta_t(W).
\]
\end{lemma}
\begin{proof}
Put $a_j=(1+x\lambda_j(A_t))^2$ and let $b_j$ be the decreasing eigenvalues of $W^\top(I+xA_t)^2W$. By the variational principle $b_j\le a_j$. Hence
\[
 \frac12\sum_{j=1}^k \log(a_j/b_j)
 \ge \frac{\sum_{j=1}^k(a_j-b_j)}{2(1+x)^2}
 \ge \frac{x}{(1+x)^2}\Delta_t(W).
\]
The last step expands the square and drops the nonnegative difference for $A_t^2$.
\end{proof}

At the fixed step $x$, the update volumes telescope. Let $Z_x$ be a leading right singular $k$-frame of $F(x)$. Projecting $F(x)W_1$ onto the corresponding left frame shows
\[
 \vol(F(x)W_1)\ge
 \left(\prod_{j=1}^k\sigma_j(F(x))\right)|\det(Z_x^\top W_1)|
 \ge |\det(V^\top F(x)V)|\,|\det(Z_x^\top W_1)|.
\]
Summing Lemma~\ref{local} gives
\begin{equation}\label{global}
 w(x)\sum_t\Delta_t(W_t)\le
 \frac{-\log|f(x)|+J_x}{x},
 \qquad J_x=-\log|\det(Z_x^\top W_1)|.
\end{equation}
Take a Haar initial frame independent of the step. We record the uniform estimate $\E J_x\le3H$. The absolute determinant of a square minor of an orthogonal matrix equals that of its complementary minor by Jacobi's identity. Thus it suffices to work at rank $m$, even when the actual update has rank $k>n/2$.

Generate the uniform $m$-space by an $n\times m$ standard Gaussian matrix. Its log volume minus that of its projection onto a fixed $m$-space has the law of $J_x$. Gram--Schmidt in $p$ rows gives successive squared lengths with chi-square laws of degrees $p,p-1,\ldots,p-m+1$. For $Y\sim\chi^2_j$,
$\log j-2/j\le\E\log Y\le\log j$. Indeed, for a unit-rate gamma variable $G$ of shape $j/2+1$, Jensen gives $\E\log G\ge-\log\E(1/G)=\log(j/2)$, and integration by parts gives $\E\log G=\E\log(Y/2)+2/j$. The other bound is Jensen. Consequently
\[
 \E J_x\le\tfrac12\log\binom nm+\sum_{j=1}^m\frac1j
 \le \tfrac12 m(1+d)+m\le3H.
\]

\subsection{Changing the sampling density}

A direct average would bound the unweighted reward by a volume comparison weakened by $(1+x)^{-2}$ at step $x$. Instead we put this factor in the sampling law. The loss to a fresh best frame is nonnegative, so dropping the upper tail on the comparison side is safe. Only the normalization penalty then multiplies the comparator gap $D$.

Assume $0<M\le1$. Start from $X=\eta/U$, with $0<\eta\le M/4$, and draw the actual step from the probability density
\begin{equation}\label{density}
 p(x)=\frac{\eta\,\ind_{\{\eta\le x\le M\}}}{Zx^2(1+x)^2},
 \qquad Z=\E[w(X)\ind_{\{X\le M\}}].
\end{equation}
For instance, draw $X$ repeatedly until $X\le M$ and an independent uniform variable is at most $w(X)$. This all happens before the first round. The weight cancels the factor on the left of \eqref{global}. By nonnegativity we may extend the two right-hand integrals to infinity. Lemma~\ref{average} and $\E(1/X)=1/(2\eta)$ give
\begin{equation}\label{ub}
 \E\Reg\le (Z^{-1}-1)D+\frac{3H}{2\eta Z}.
\end{equation}
Here $Z\ge3/16$ and
\[
 1-Z\le \eta/M+2\eta\log(M/\eta),
\]
using $1-w(x)\le2x$. The same weights work on all input spectra and need no products outside the played frame. This is the BGHS real update with a changed distribution.

Set $L=\log(e+B/H)+1/M$ and choose
$\eta=\frac14\min\{M,\sqrt{H/(BL)}\}$, taking the second term as infinity for $B=0$. If $\eta=M/4$, then $BM L\le H/M$. Otherwise
$\log(M/\eta)=\log(4M\sqrt{BL/H})\le C L$
since $L\ge1$ and $M\le1$. Substitution into \eqref{ub} proves the second entry in \eqref{narrow}. The zero step with a Haar frame gives expected regret at most $S-D$, which proves the first entry by choosing the better bound in advance. For $M\ge1$ use cap one. At $B=S$, if $S\le H$ the trivial bound suffices, and otherwise the additive $H$ is absorbed in the square root. This proves all claimed upper bounds.

\paragraph{What follows by retuning BGHS.}
At $k\le n/2$, the uncapped upper rate in \eqref{wide} already follows from the proof of BGHS Theorems~3--4. Before selecting a base, their estimate on page~11 reads
\[
 \E\Reg\le\frac{3k(1+\log(n/k))}{4\eta}
   +b_*T\eta\log(e/\eta)
\]
with $b_*=k$ or $1$. The same proof uses only $\Lambda_k(A_t)\le b_*$ in this term, so take $b_*=\min(k,b)$. Here $b_*T\asymp S$ and $k(1+\log(n/k))\asymp H$. For $S>H$ take $\eta=\sqrt{H/(S\log(e+S/H))}$. Otherwise use the bound $S$ from the zero step. This argument uses an unbounded step law. The bounded support, high-rank dependence, partial budgets and converse for all joint laws require further arguments.

\paragraph{Tuning the original family.}
For spectral inputs, an alternative is to retain $X=\eta/U$ without rejection. Each $\Delta_t\le m$, so \eqref{global} gives
$\E\Reg\le3H/(2\eta)+mT\E[1-w(X)]$.
For $\eta\le1$ the final expectation is at most $\eta+2\eta\log(1/\eta)$. With $\eta=\min\{1,\sqrt{d/(T\log(e+T/d))}\}$ this proves the order in \eqref{mainrate}. If $T\le d$ use $\Reg\le mT$ directly.

A change of base can matter. In BGHS Theorem~3 the base is
\[\eta_0=\min\{1,\sqrt{(1+\log(n/k))/(T(1+\log T))}\}.\]
Take $n=\lceil e^{\sqrt T}\rceil$, $k=n-1$ and $A_t=\diag(0,1,\ldots,1)$. For a Haar initial omitted line let $g$ be its squared first coordinate. With probability at least $1/4$, both $g\le2/n$ and $U\ge1/2$. The omitted line evolves by inverse transpose. On this event the loss at round $t$ is
\[
 \frac{1}{1+(g/(1-g))(1+\eta_0/U)^{2(t-1)}}
 \ \ge\ \frac{1}{1+2e^{4T\eta_0}/(n-2)} .
\]
Since $4T\eta_0=o(\log n)$, the expected regret is linear while \eqref{mainrate} is sublinear. Their stated bound scales with $k$ and remains valid.

\section{Three tests for a hidden step}\label{tests}
We now construct a distribution of hard inputs for a horizon $N$. First work at rank $m\le n/2$ with rank-$m$ projectors. All lower-bound costs in this section and Section~\ref{mix} are divided by $m$. Each estimate is uniform over the initial frame, with expectation only over the stated input randomization.

\paragraph{Passing to high rank.}
When $k>n/2$, replace each test projector $P$ by $I-P$. The omitted frame of the rank-$k$ learner evolves by the inverse transpose, and
\[
 (I+\mu(I-P))^{-1}=(I+\mu P)/(1+\mu).
\]
The omitted frame follows precisely the rank-$m$ update. Under this replacement the gain changes by an action-independent constant for both learner and comparator. Thus normalized regrets agree. This identity is used only for projector inputs.

\subsection{A constant space}
Repeat a random rank-$m$ projector $P$ with $\E P=(m/n)I$. A uniform set of coordinate axes suffices. For a compression eigenvalue $v$ of $W_1^\top P W_1$, the corresponding reward after $j$ updates is
\[
 f_j(v)=\frac{(1+\mu)^{2j}v}{1+((1+\mu)^{2j}-1)v}.
\]
This follows by orthonormalizing the powered frame using its Gram matrix. Concavity bounds expected normalized reward by $f_j(m/n)$. For $j\le d/(4\mu)$ the expected loss is at least
$(e^d-1)/(e^d-1+e^{d/2})\ge 1/(1+\sqrt2)>2/5$.
Including the first round, the expected normalized regret satisfies
\begin{equation}\label{const}
 C_N(\mu)\ge\tfrac1{10}\min\{N,d/\mu\},\qquad C_N(\mu)\ge1/2 .
\end{equation}
Use infinity for division by zero.

\subsection{Complementary pairs}
Work in a fixed $2m$-dimensional subspace with projector $Q$. The learner's projected initial space can be extended to an $m$-space there, independently of the split below. Evolve that space with the same updates. At each round the projection of the original space is contained in this auxiliary space, since all updates act within $Q$ and are the identity outside. Its projector dominates $QW_t W_t^\top Q$ in positive semidefinite order. Bounding the auxiliary reward from above therefore suffices.

Choose a Haar rank-$m$ projector $P$ in this subspace, alternate $P,Q-P$ and use $P$ on any last odd round. Each pair multiplies the auxiliary space by the scalar $1+\mu$ and the comparator in $P$ earns one per pair and one on the last round. Write $D_0$ for the compression of $P$ to the starting auxiliary frame, and $\gamma=(1+\mu)^2-1$. For each eigenvalue $v$ of $D_0$, the pair loss is
\[
 1-v-\frac{1-v}{1+\gamma v}
 \ \ge\ (1-(1+\mu)^{-2})v(1-v).
\]
The mean of $\tr(D_0-D_0^2)/m$ is $m^2/[4(m+1)(2m-1)]\ge1/9$. Indeed, take the auxiliary frame as the first $m$ coordinates. For a diagonal entry of $P$ the first two moments are $1/2$ and $(m+2)/(4(m+1))$, by the beta distribution of the sum of $m$ squared coordinates on the unit sphere in $2m$ dimensions. The identity $\sum_{j\ne i}P_{ij}^2=P_{ii}-P_{ii}^2$ and symmetry give the sum over the $m$ cross-block entries. Thus for $N\ge2$,
\begin{equation}\label{alt}
 A_N(\mu)\ge N\min\{1,\mu\}/64 ,
\end{equation}
using $1-(1+\mu)^{-2}\ge(3/4)\min(1,\mu)$.

\subsection{An interval and its two tails}

The four blocks are tilted so that on a whole interval of steps the normalized two-dimensional product has bounded powers. Repeating the same construction in parallel must still control an initial frame that mixes the planes. Below the interval the iterate moves slowly, which limits how much it could beat the fixed comparator. Both estimates are needed when we average over intervals.

\begin{lemma}[Tilted cycles]\label{tilt}
For $0<s\le z\le1/10$, put $\eps=s/z$. A deterministic stream of rank-$m$ projectors has normalized signed regret $F_z$ satisfying, for every initial frame,
\[
 F_z(\mu)\ge
 \begin{cases}
 -2\eps N,&0\le\mu<s,\\
 \eps N/16-6/s,&s\le\mu\le z,\\
 -N,&\mu>z.
 \end{cases}
\]
\end{lemma}
\begin{proof}
In each of $m$ disjoint planes put
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Z_0=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 J=c Z_0+\sqrt{1-c^2}X,\quad h=\eps/2,\quad c=1-h^2/2 .
\]
Use the projectors $(I+B)/2$ for $B=X,-Z_0,-X,J$ in that order, each for $\ell=\lfloor1/z\rfloor$ rounds. Use the same blocks in parallel, zero on unused coordinates. Repeat $a=\lfloor N/(4\ell)\rfloor$ cycles. Pad with the projector onto the leading lines of $J-Z_0$ in the planes. These lines earn $2\ell+\ell h/2$ per cycle per unit of rank and attain the maximum on the padding. Indeed the cycle sum is $2\ell I+\ell(J-Z_0)/2$ in each plane and $J-Z_0$ has eigenvalues $\pm h$.

\paragraph{Inside the interval.}
Write $u=\log(1+\mu)$ and $y=\ell u/2$. The identity $I+\mu P=e^{uP}$ for projectors gives the planar cycle product $e^{4y}G$, where
\[
 G=e^{yJ}e^{-yX}e^{-yZ_0}e^{yX},\qquad \det G=1 .
\]
Expanding $e^{yB}=\cosh y\,I+\sinh y\,B$ and using $XZ_0=-Z_0X$ gives
\[
 t=\tfrac12\tr G
 =1-\left(2c\sinh^2y-(1-c)\right)\sinh^2y .
\]
Here $2\eps/5\le y\le1/2$ since $\ell\ge0.9/z$ and $u\ge\mu/(1+\mu)$. Thus $h\le5y/4$, $c\ge7/8$ and
$1-t\ge(7/4-25/32)y^4\ge0.96y^4$, while $t\ge1-2\sinh^4(1/2)>0$.
The linear term of $G-I$ is $y(J-Z_0)$. Majorizing the higher terms by those of $e^{4y}$ gives
$\|G-I\|\le yh+8y^2e^{4y}<61y^2$.
With $\phi=\arccos t$, Cayley--Hamilton now gives
\[
 G^a=\cos(a\phi)I+\frac{\sin(a\phi)}{\sin\phi}(G-tI),\qquad
 \|G^a\|\le1+\frac{2\|G-I\|}{\sqrt{0.96}\,y^2}\le130 .
\]

The log volume of a frame after one update, before reorthogonalizing, is at least $u$ times the reward. Each compression eigenvalue $v$ contributes
$\tfrac12\log(1-v+ve^{2u})\ge uv$.
The accumulated log volume per unit of rank is at most the log operator norm of the full product, including the identity on unused coordinates. This handles arbitrary coupling across planes. The normalized reward over complete cycles is at most $2a\ell+\log(130)/u$. Subtraction and $\ell\le1/s$ give
\[
 F_z(\mu)\ge\eps N/16-\eps\ell/4-\log(130)/u
 \ge\eps N/16-6/s .
\]

\paragraph{Below the interval.}
Projecting $(I+\mu P)W$ off the old space and using its smallest singular value at least one bounds the largest sine of a principal angle by $\mu$. The difference of the old and new projectors has trace zero and trace norm at most $2m\mu$, by the principal angle decomposition. The change in normalized reward against any fixed positive contraction is therefore at most $\mu$. Comparing every action in one cycle with the frame at its start costs at most $\mu\sum_{j=0}^{4\ell-1} j\le8\mu\ell^2$. The cycle comparator dominates the starting frame. Summing gives $F_z(\mu)\ge-2\mu\ell N\ge-2\eps N$. Above the interval use the reward range.
\end{proof}

\section{A distribution that works for every draw}\label{mix}

There is a sign issue in mixing hard instances. A learner outside a cycle's target interval might earn more than the fixed comparator. We give a continuum of upper cutoffs $z$ equal weight per unit length. At a realized step $\mu$, cutoffs above $\mu$ contribute a logarithm through integration of $1/z$. Cutoffs below $\mu$ have total length at most $\mu$, so a complementary pair can pay for their possible negative regret. A constant space handles the smallest steps.

\begin{proposition}\label{macro}
For every $N$ there is a distribution on $N$ rank-$k$ projectors forcing expected regret divided by $m$ of at least
\[
 2^{-19}\min\{N,\sqrt{Nd\log(e+N/d)}\}
\]
for every pair $(\mu,W_1)$. When $0<M\le1/10$ a second distribution forces order at least $\min\{N,\sqrt{Nd/M}\}$ for every $0\le\mu\le M$.
\end{proposition}
\begin{proof}
Use the complement reduction of Section~\ref{tests} as necessary. For $N=1$ use the constant test. Put $x=N/d$ and $L=\log(e+x)$. If $x<e^{16}$ and $N\ge2$, mix the constant and complementary tests equally. For $\mu<1/1024$ use \eqref{const}, which gives at least $N\min(1,1024/e^{16})/10$. Otherwise \eqref{alt} gives at least $N/65536$. The other test is nonnegative in expectation.

For $x\ge e^{16}$ choose
\[
 s=32/\sqrt{xL},\qquad R_*=sNL=32\sqrt{NdL}.
\]
We have $sR_*=1024d$, $sL\le1$, $d/s\le N$ and
\[
 L/8\le \log(1/(10s))=
 \tfrac12\log x+\tfrac12\log L-\log320\le L .
\]
These follow from $L-1\le\log x\le L$ and $L\ge16$. Mix the tests with unnormalized masses
\begin{equation}\label{dual}
 32768\,C_N+128\,A_N+\int_s^{1/10}F_z\dd z .
\end{equation}
The last component uses a uniform cutoff with total mass $1/10-s$. Divide by the total mass, which is below $2^{16}$.

If $\mu<s$, the integral costs at worst $-2R_*$. The constant contribution is at least $32768d/(10s)=3.2 R_*$. For $s\le\mu\le1$, the region $z<\mu$ costs at worst $-\mu N$. The remaining integral is at least
\[
 \frac{sN}{16}\big(\log(1/(10s))-\log(\mu/s)\big)-0.6/s .
\]
This is valid also when the region is empty. The alternating term supplies at least $2\mu N$, paying for both the uncovered region and the missing logarithm since $\log(\mu/s)\le\mu/s$. The result is at least $R_*/128-0.6/s\ge R_*/256$. Finally, for $\mu>1$ the alternating term gives at least $2N$ whereas the integral is at least $-N/10$. Division by the total mass proves the first assertion.

For the capped assertion use \eqref{const} alone if $NM/d\le1024$, obtaining at least $N/10240$. Otherwise put $z=M$, $s=32\sqrt{dM/N}$ and $\eps=s/M$. Mix $32768$ parts of the constant test with one part of this tilted test. For $s\le\mu\le M$ the latter gives at least $\eps N/32$ since $s\eps N=1024d$. When $\mu<s$, the constant test gives at least $d/(10s)=\eps N/10240$, paying for $-2\eps N$ after weighting. This proves the second assertion.
\end{proof}

The distribution is independent of the learner's law. Integrating over any joint draw and fixing a stream yields one deterministic oblivious input for that law. This interchange is valid because signed regret is bounded. A single deterministic stream cannot work against every draw, since step zero and an optimal starting frame would have zero regret on it. Proposition~\ref{macro} and Section~\ref{upper} prove Theorem~\ref{main}.

\section{Serializing the adversary}\label{serial}

Dividing a rank-$k$ projector by $k$ would also divide the effective step. Instead we reveal mutually orthogonal pieces in succession.

\begin{lemma}\label{serialize}
Write a rank-$k$ projector $P$ as a sum of pairwise orthogonal projectors $P_1,\ldots,P_h$. Replacing a round by these $h$ rounds preserves the final space and cannot increase the total learner reward on this block. It preserves both the fixed comparator and the sum of instantaneous optimum rewards.
\end{lemma}
\begin{proof}
Before piece $j$ the unnormalized frame is $Y=(I+\mu\sum_{i<j}P_i)W$, where $W$ starts the block. Its Gram matrix dominates $I$ and $P_jY=P_jW$. Hence the reward on piece $j$ is
\[
 \tr((Y^\top Y)^{-1} W^\top P_j W)\le\tr(W^\top P_jW).
\]
Summing proves the claim. The product of all updates is $I+\mu P$. Every piece has rank at most $k$, so their instantaneous optima add to $\tr P=k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{caps}, lower bounds]
Let $r=\min(k,\lfloor b\rfloor)$ and $h=\lceil k/r\rceil$. Split each rank-$k$ test projector into $h$ pieces of rank at most $r$. Since $r\ge\min(k,b)/2$ and $k(1-k/n)\le m\le 2k(1-k/n)$, we have
\[
 \rho/4\le m/h\le2\rho .
\]
If $T<h$, use $T$ orthogonal rank-$r$ projectors with a uniform common rotation. Their total rank is at most $k$, so $D=0$. By the same comparison as Lemma~\ref{serialize}, expected regret is at least $Tr(1-k/n)\ge S/2$ uniformly in the step.

Otherwise $N_0=\lfloor T/h\rfloor$ satisfies $mN_0\ge S/8$. Use zero gains to fill unused rounds. At $B=S$ apply the first part of Proposition~\ref{macro} to $N_0$ rounds, then serialize. This gives \eqref{wide}, since $mN_0\asymp S$ and the logarithms are comparable.

For $0<M\le1$ the constant test over $N_0$ rounds has $D=0$ and yields
$\Omega(\min\{S,H/M\})$ by \eqref{const}. If $B\le2048H/M$ this suffices for \eqref{narrow}, since $\log(e+2048/M)=O(1/M)$. Otherwise take
\[
 N=\min\{N_0,\lfloor B/m\rfloor\},\qquad B/8\le mN\le B .
\]
For any two rank-$k$ frames their rewards on a positive contraction differ by at most $m$, by considering both the frames and their complements. Thus $D\le B$, which survives serialization. The first distribution in Proposition~\ref{macro} gives $\Omega(\sqrt{BH\log(e+B/H)})$ because $N/d>256/M$. If $M\le1/10$ the second also gives $\Omega(\sqrt{BH/M})$. For larger caps the first covers this term up to a constant. The maximum of the three lower bounds is at least a constant times the claimed expression.

For $M>1$ and $b\ge n/2$ we can restore the floor at effective cap one by repeating $(I+P)/4$ for a random rank-$k$ projector $P$ with uniform orientation. Its trace is $(n+k)/4\le b$, and $D=0$. The scalar part cancels in regret and the update is equivalent to a projector step $\mu/(4+\mu)\le1$. Thus \eqref{const} and complementation on $P$ give $\Omega(\min\{S,H\})$. The same unrestricted large-budget test finishes this case. Finally, at cap zero repeat $\min(1,b/k)P$ with uniform orientation. Every fixed initial frame has expected regret $S$ and $D=0$.
\end{proof}

\section{What must a good distribution look like?}\label{bits}

We give two restrictions on the step. Let $R$ be the worst expected signed regret divided by $m$ on streams of $T$ rank-$k$ projectors. Write $r=R/T$. Complementation allows us to work at rank $m$. The same necessary conditions with the same definitions hold if the supremum is taken over all positive contractions.

\begin{proposition}[A necessary tail]\label{tail}
If $r<2^{-22}$, put $a=d/(2048 R)$. For every $z\in[a,a/(2^{22}r)]$,
\[
 \PP(\mu>z)\ge \frac{a}{32z}.
\]
\end{proposition}
\begin{proof}
By \eqref{const}, $R\ge1/2$, $T\ge2$ and $p=\PP(\mu<a)\le10/2048<1/128$. By \eqref{alt},
$(1-p)\min(1,a)\le64r$, hence $a\le65r$. The stated range thus has $z<1/10$. Write $q=\PP(\mu>z)$ and $\eps=a/z\ge2^{22}r$. Lemma~\ref{tilt} applied with $s=a$ gives
\[
 r\ge(1-p-q)\eps/16-6/(aT)-2p\eps-q .
\]
Now $R+6/a\le2^{15}R$ since $d\ge\log2$. Rearranging gives $q\ge\eps/32$ as claimed.
\end{proof}
The lower cutoff and upper endpoint depend on the achieved regret. The assertion neither singles out a unique distribution nor requires an infinite mean.

\begin{theorem}[Random bits]\label{seed}
For independent draws $\mu,\mu'$ of the marginal step law,
\begin{equation}\label{collision}
 \PP(\mu=\mu')=\sum_x \PP(\mu=x)^2\le170 R/T ,
\end{equation}
where the sum runs over atoms. Conversely, for spectral gains the order in Theorem~\ref{main} is attainable with at most
\[
 nk\lceil\log_2(4nkT)\rceil+\lceil\log_2(kT^2)\rceil
\]
independent fair bits for the entire draw in exact real arithmetic. Thus for fixed $n,k$ the necessary and sufficient order of the worst-case number of bits is $\log T$ as $T\to\infty$.
\end{theorem}

\subsection{An input aimed at one atom}

Put $u(x)=\log(1+x)$ and $h(x)=\min\{T,1+1/u(x)\}$, with $h(0)=T$. In the constant test, for $j\le1/(2u(x))$ the expected gap is at least $1/(1+e)>1/4$, since $m/n\le1/2$. The number of such rounds is at least $h(x)/3$, using $\lfloor v/2\rfloor+1\ge(1+v)/3$ for $v\ge0$. Therefore
\begin{equation}\label{hcost}
 \E h(\mu)\le12R .
\end{equation}

Fix an atom $x>0$, write $u=u(x)$ and take $\ell=\lceil2/u\rceil$, $g=e^{\ell u}$. Suppose $T\ge2\ell$. Write $P_\alpha$ for the line projector at angle $\alpha$ to $e_1$. The product $B_\alpha=I+(g-1)P_\alpha$ of $\ell$ updates sends $e_1$ to a vector of slope
\[
 \frac{(g-1)t}{g+t^2},\qquad t=\tan\alpha .
\]
At $t=0$ this is zero, and at $t=\sqrt g$ it is $\sinh(\ell u/2)>1$. Choose the slope to be one. By rotating the construction, $C=B_{\alpha+\pi/4}B_\alpha$ sends $e_1$ to the second coordinate line. In particular $C_{11}=0$.

In each of $m$ planes start with $a=\lfloor(T-2\ell)/2\rfloor$ copies of $P_0$, use the two blocks just constructed, then finish with $b'=T-2\ell-a$ copies of $P_0$. As before the gains vanish off the planes. The planar product is
\[
 \diag(e^{b'u},1) C \diag(e^{au},1).
\]
Its largest possible entry, the one with both outer exponential factors, vanishes. Each of the three remaining entries has modulus at most $e^{(b'+2\ell)u}$, so the norm is at most $\sqrt3\,e^{(b'+2\ell)u}$. By the log-volume argument in Lemma~\ref{tilt}, the learner's normalized reward at the atom is at most $b'+2\ell+\log(\sqrt3)/u$. The comparator along the first lines earns at least $a+b'$. Here $T\ge2\ell$ implies $h(x)=1+1/u$. Since $a\ge T/2-\ell-1/2$ and $3\ell+1/2+\log(\sqrt3)/u\le7h(x)$, the normalized regret is at least $T/2-7h(x)$. At every other step it is at least $-2\ell\ge-4h(x)$ since the comparator is perfect on the outer rounds. This last estimate is why the two long constant stretches are useful.

Consequently $R\ge \PP(\mu=x)T/2-7h(x)$. This is trivial also for $x=0$ or $T<2\ell$ since then $h(x)\ge T/4$. Integrate the pointwise bound on $\PP(\mu=x)$ against the step distribution and use \eqref{hcost} to get \eqref{collision}. Any sampler using at most $q$ bits has at most $2^q$ steps and collision probability at least $2^{-q}$. At fixed dimension an optimal-order bound requires
\[
 q\ge\tfrac12\log_2 T-\tfrac12\log_2\log T-O_{n,k}(1).
\]
This concerns the joint seed and the marginal discrete step. A random initial frame may already encode the step.

\subsection{Discretizing the entire draw}

Use the independent law of Section~\ref{upper}. Generate the initial space with an $n\times k$ matrix $G$ of independent standard normals. Use a deterministic fixed frame if its rank is deficient. This last convention matters on a grid.

A bounded rational function with numerator and denominator degrees at most $D_0$ and no poles on an interval has total variation at most $D_0$ times its range width. Indeed the sum of absolute increments along a partition is the integral of the number of crossings of a level. Except for endpoint levels each crossing requires a distinct polynomial root. The constant case is immediate. A monotone quantile cannot increase variation. Replacing a uniform input by one of $K$ equally likely cell midpoints changes the mean by at most the variation divided by $2K$, by bounding each half-cell using its own variation.

For a fixed full-rank starting matrix and step $x$, let $Y=(I+xA_{t-1})\cdots(I+xA_1)G$. Differentiating a determinant shows that round $t$ earns
\[
 \frac{[s^1]\det(Y^\top(I+sA_t)Y)}{\det(Y^\top Y)} ,
\]
where $[s^1]$ extracts the linear coefficient. Both degrees in $x$ are at most $2k(t-1)$ and the denominator is positive. The reward range has width at most $m$. Using a fixed fallback matrix in the rank-deficient case gives the same bound on variation. Total variation in $x$ is thus at most $mkT(T-1)$. Taking $K=2^{\lceil\log_2(kT^2)\rceil}$ step quantiles costs at most $m/2$ in expectation.

Now fix everything except one entry of $G$. Only one column of $Y$ varies, affinely. Multilinearity in the two appearances of $Y$ gives degree at most two in that entry. The denominator is nonnegative on the line. If identically zero, the fallback is constant in this entry. Otherwise at most one real zero is possible. Boundedness makes the singularity removable, and assigning the fallback there adds at most $2m$ variation. Thus each coordinate has total variation at most $4mT$ for the full reward, uniformly even after other entries have been discretized. Use $J=2^{\lceil\log_2(4nkT)\rceil}$ normal quantiles per entry. Sequential replacement costs at most $2mnkT/J\le m/2$ in total. The combined additive $m$ preserves the spectral order. This proves Theorem~\ref{seed}. Exact deterministic quantile values and exact matrix arithmetic are assumed. The theorem does not bound numerical precision or bit operations.

\section{Finite comparisons and limitations}\label{finite}

The numerical work checks the identities used in the proof and tests how the laws behave on a small known menu. It cannot estimate a worst case over all streams. The questions and primary tests were recorded before running the code. Table~\ref{results} keeps the cases where the weighted law performed worse.

\begin{table}[ht]
\centering
\small
\begin{tabular}{rrrrrr}
\toprule
$T$ & Streams & Best single & Clipped & Weighted & Best mixture\\
\midrule
64   &14 & 3.6667 & 2.7996 & 3.3244 & 2.6027\\
256  &18 &14.9771 & 9.0443 &13.2977 & 5.7595\\
1024 &18 &47.4547 &29.8327 &34.7224 &12.8333\\
\bottomrule
\end{tabular}
\caption{Largest expected signed regret on each planar menu, lower is better. All methods use the same 82 steps and a uniform initial line. Each column is optimized separately on the menu. Clipped uses $\min(1,\eta/U)$. Weighted uses \eqref{density} with $M=1$. The last column solves for the distribution over all steps by linear programming.}\label{results}
\end{table}

The menu contains a constant projector, alternating complementary projectors and the four-block word of Lemma~\ref{tilt}, with block lengths $4,8,16,32$ when a period fits and parameters $\eps=1/8,1/4,1/2,1$. Short blocks are included even outside the lemma's range. Steps are zero and $2^{-10+j/8}$ for integers $0\le j\le80$. The two parametric laws put their mass on the grid by geometric bin boundaries, optimizing $\eta$ over positive grid points. This finite comparison allows bases beyond the proof restriction $\eta\le M/4$. The weighted law at $\eta=1$ is interpreted by a point-mass limit.

For details of the angular average, write $p=e^{2i\alpha}$ for the projector's line and $q=e^{2i\theta}$ for the current direction. The gain is $(1+\operatorname{Re}(\bar p q))/2$. In complex coordinates the vector update is $v\mapsto(1+x/2)v+(x/2)p\bar v$. Dividing by its conjugate gives
\[
 q\longmapsto(q+\tau p)/(1+\tau\bar p q),\qquad \tau=x/(2+x).
\]
The composition is holomorphic on the closed disk and the initial angle is uniform. Thus the mean at each round is the composition evaluated at zero. The fixed optimum is $(T+|\sum_t p_t|)/2$.

Primal and dual values agreed to within $3\cdot10^{-13}$. An independently written 85-digit calculation at $T=64$ used the same angular identity and recovered the value $2.602717447795457$ with three grid points in the mixture. Of its 1,148 entries, 223 were negative. A subsequent check used the real product $Y$ of past updates instead. The mean line projector equals
\[
 \frac{YY^\top+|\det Y| I}{\tr(YY^\top)+2|\det Y|}.
\]
Indeed in singular coordinates with singular values $a,b$ the mean first weight is $a/(a+b)$ by the substitution $t=\tan\theta$ in the angular integral, and symmetry cancels the cross term. Across all 4,100 entries the two formulas agreed to within $3\cdot10^{-14}$.

The primary checks also covered 900 frame cases in dimensions two through ten and 81 powers of the normalized tilted product. The largest tested norm rounded to $2.022$. Outside the interval, one test had half-trace below $-342$, so bounded powers would be false there. Eight further high-precision checks of the two-block construction in Section~\ref{bits} had maximum relative residual below $3\cdot10^{-84}$. These are numerical diagnostics. The proofs use none of the measured constants.

\section{Scope and antecedents}

Matrix-based methods for adversarial PCA include randomized online PCA~\cite{wk} and the minimax analysis of Nie, Kot{\l}owski and Warmuth~\cite{nie}. Online eigenvector algorithms~\cite{ghm,ftcl} also address computational cost beyond the statistical rate. Our lower bounds restrict the update as well as the state. A bound on storage alone would describe a larger class. In the other direction, a scalar bandit observation~\cite{kn} would not in general allow the update~\eqref{oja}. Stochastic optimization for PCA~\cite{arora} and streaming convergence of Oja's algorithm~\cite{al} concern a different input model.

Garber~\cite{garber} relates Oja's iteration to multiplicative weights for sequences with shared eigenvectors. BGHS~\cite{bghs} provide the real random-step algorithm, analytic averaging and singular volume argument for general oblivious gains. We transfer their distinction between averaging growth and counting successful scales to the adversary, including a charge for steps outside each covered interval. Zheng~\cite[Proposition~7 and Theorem~10]{zheng} gives a four-step return and treats predetermined vanishing schedules under additional hypotheses. Our adversary sees a joint law and must use the same input against all its draws. Theorem~\ref{seed} counts the random bits for a single trajectory.

The present results explain a limitation of trying to improve the expectation by changing only the distribution of a real scalar. They do not decide the optimality of more general updates using played products, adaptive-input learning, bandit feedback or the best confidence guarantee. We make no claim of practical superiority or of priority over unindexed work.

\end{document}